\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Site overlap forces link fluctuations in the two-dimensional Edwards--Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, site overlap, link susceptibility, energy correlations}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\av}[1]{\langle #1\rangle_J}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Site overlap forces link fluctuations in the\\two-dimensional Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 11, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25110852}\end{center}
\begin{abstract}
We consider free squares of side \(L\) in the zero-field Edwards--Anderson model at a fixed positive temperature with independent standard Gaussian or symmetric unit couplings. If the mean squared site overlap stays bounded away from zero along a sequence of squares, the thermal link susceptibility grows at least as \((\log L)^3\) along that sequence. The same lower bound holds for the sum per site of mean squared connected bond correlations restricted to distances between \(L^\alpha\) and \(L^\gamma\), for every fixed \(0<2\alpha<\gamma<1\). The proof normalizes a thermal response separately on each separating cut, then combines the cuts before estimating the variance. We give two sufficient conditions for vanishing site overlap, one in terms of cumulative bond correlations and the other in terms of the decrease in expected link overlap under small perturbations of the couplings. Both allow sparse sequences of scales after taking the large-box limit. Their validity at low temperature remains open.
\end{abstract}

\section{Site and link fluctuations}

Two independent spin configurations in the same sample can be compared at sites or along bonds. The site overlap measures their agreement up to a global spin flip when squared. The link overlap measures agreement of the relative signs across neighboring sites. We ask how strongly the second quantity must fluctuate if the first detects order.

Let \(\Lambda=\{1,\ldots,L\}^2\) with \(V=L^2\) vertices and nearest-neighbor edges \(E\). Write \(\av{\cdot}\) for the free Gibbs expectation with weight
\[
 \exp\left(\beta\sum_{e\in E}J_e X_e\right),\qquad
 X_e=\sigma_x\sigma_y\quad(e=xy),\qquad \sigma_x\in\{-1,1\}.
\]
Fix \(0<\beta<\infty\). The \(J_e\) are independent with a common law, either standard Gaussian or uniform on \(\{-1,1\}\). Write \(\E\) for disorder expectation. Superscripts index independent replicas conditional on \(J\). Put
\[
 R=\frac1V\sum_{x\in\Lambda}\sigma_x^1\sigma_x^2,\qquad
 U=\frac1{|E|}\sum_{e\in E}X_e^1 X_e^2,\qquad
 \chi_{\rm link}=|E|\,\E\Var_J(U).
\]
The variance is over the two replicas at fixed disorder. Define
\[
 C_{ef}=\av{X_eX_f}-\av{X_e}\av{X_f},\qquad
 H_L(I)=\frac1V\sum_{\substack{e,f\in E\\d(e,f)\in I}} C_{ef}^2,
\]
where \(d(e,f)\) is the minimum sup-norm distance between endpoints of the two edges. We count ordered pairs and use natural logarithms unless indicated otherwise. Introduce the spatial average
\[
 P_L=\frac1{V^2}\sum_{a,b\in\Lambda}\E|\av{\sigma_a\sigma_b}|
 \ \ge\ \frac1{V^2}\sum_{a,b\in\Lambda}\E\av{\sigma_a\sigma_b}^2
 =\E\av{R^2}.
\]

\begin{theorem}\label{main}
Fix \(0<2\alpha<\gamma<1\). There are constants \(K<\infty\) and \(\delta>0\) depending only on the disorder law, \(\beta,\alpha,\gamma\), such that for all sufficiently large \(L\),
\begin{equation}\label{band}
 P_L^2\le K L^{-\delta}
 +K\frac{\E\sqrt{H_L([L^\alpha,L^\gamma])}}{(\log L)^{3/2}} .
\end{equation}
Consequently, if \(\E\av{R^2}\ge q_0>0\) along a sequence with \(L\to\infty\), then eventually along that sequence
\begin{equation}\label{lower}
 \min\big\{\E H_L([L^\alpha,L^\gamma]),\,\chi_{\rm link}\big\}
 \ge c q_0^4(\log L)^3
\end{equation}
for some \(c>0\) depending only on the same parameters.
\end{theorem}

To see why the link susceptibility enters, write \(m_e=\av{X_e}\). Conditional independence gives \(\Cov_J(X_e^1 X_e^2,X_f^1 X_f^2)= C_{ef}^2+2m_e m_f C_{ef}\). Thus for every \(I\),
\begin{equation}\label{identity}
 |E|\chi_{\rm link}=\E\left[\sum_{e,f}C_{ef}^2+2m^\top C m\right]\ge V\,\E H_L(I).
\end{equation}
Positivity of the covariance matrix applies to the full quadratic form. We need no positivity of its individual terms.

A contribution from pairs of nearby bonds alone cannot account for site order. Even the range from \(L^{1/4}\) to \(L^{3/4}\) must carry a diverging sum per site. The variance of \(U\) itself could still tend to zero, since the susceptibility includes a factor of order \(L^2\).

\begin{theorem}\label{prefix}
Suppose that for some \(0<\gamma<1\) and \(A<\infty\), for all sufficiently large \(L\) and all \(1\le s\le L^\gamma\),
\begin{equation}\label{cumul}
 \E\sqrt{H_L([0,s])}\le A\,[\log(2+s)]^{3/2}.
\end{equation}
Then \(P_L=O_{\beta,A,\gamma}((\log\log L)^{-1/2})\).
\end{theorem}

By Jensen, the upper bound \(\E H_L([0,s])\le A^2[\log(2+s)]^3\) suffices. Theorem~\ref{prefix} uses this scale of growth at every cutoff. A bound of order \((\log L)^3\) at a single cutoff would be compatible with~\eqref{lower}. Neither theorem determines whether site order persists at low temperature.

\subsection{Context and proof idea}

The link susceptibility has been studied as a way to distinguish pictures of the spin-glass phase, for example in the three-dimensional numerical work of the Janus Collaboration~\cite[Sec.~7.3]{Janus}. The squared connected correlation in \(H_L\) has a familiar replica interpretation. With \(a=\av{X_eX_f}\) and \(b=\av{X_e}\av{X_f}\), link products with replica pairs \(12,12\), \(12,13\) and \(12,34\) have respective expectations \(a^2,ab,b^2\). The combination \(1,-2,1\) gives \(C_{ef}^2\). See Altieri, Parisi and Rizzo~\cite[Eq.~(35)]{APR} for the corresponding combination in the study of composite operators.

Gauge symmetry relates geometry to sensitivity to disorder. In the disorder-chaos arguments of Chatterjee~\cite{Ch} and Chen, Kim and Sen~\cite{CKS}, spectral support connecting the two sites forces damping under a perturbation of the couplings. Here we use the sign reversal across each separating cut to estimate a first absolute moment under the original disorder law. The sign reversal makes the conditional mean zero, so an \(L^1\) Poincar\'e inequality bounds the absolute moment by the mean length of a derivative or a discrete gradient. The replicas in \(R\) and \(U\) share the same couplings throughout.

For a given pair of sites, the vector of thermal covariances with bonds on a cut measures the response of the pair to perturbing those couplings. We divide that vector by its length separately on each cut. A single thermal variance then controls a weighted sum of the lengths. This retains the covariances \emph{between} cuts. Averaging over centers restricts how often a bond pair can enter, and its separation restricts how far apart the cut radii can be. Equal mass on each dyadic range of radii gives Theorem~\ref{main}. To prove Theorem~\ref{prefix}, we put more mass on scales with smaller bond response. Section~4 gives a test for individual pairs.

Theorem~\ref{sparse} in Section~5 takes a limit superior in \(L\) at each fixed distance cutoff \(s\). If the resulting quantity in~\eqref{cumul} satisfies the bound along some sequence \(s\to\infty\), however sparse, then \(P_L\to0\). An alternative test compares the mean link overlap at identical couplings with that at slightly different couplings. When corresponding couplings have correlation \(e^{-t}\), a drop of at most \(C t(\log(1/t))^3\) after taking the limit superior in \(L\) suffices along some sequence \(t\downarrow0\). The key estimate bounds the cumulative squared bond response through distance \(s\) by a constant times \(s^2\) times the drop at \(t=s^{-2}\).

\section{Thermal tests on separating cuts}

For this section the graph may be any finite graph with the same free zero-field model. A cut separating \(a\) and \(b\) is an edge boundary \(S=\partial D\) with \(a\in D\), \(b\notin D\). Write
\[
 Y=\sigma_a\sigma_b,\qquad F=\av{Y},\qquad
 u_e=\Cov_J(Y,X_e).
\]
All vector norms are Euclidean. For sets of edges \(S,T\), \(C_{S,T}\) is the corresponding rectangular block of the bond covariance matrix, with operator norm \(\norm{\cdot}_{\rm op}\).

\begin{lemma}\label{cut}
For any separating cut \(S\),
\begin{equation}\label{onecut}
 \E|F|\le A_\beta\,\E\norm{u_S},\qquad
 A_\beta=\begin{cases}
 \sqrt{\pi/2}\,\beta &\text{for Gaussian couplings},\\
 (\pi/2)(e^{4\beta}-1)/4 &\text{for symmetric unit couplings}.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Condition on the couplings off \(S\). Flipping the spins in \(D\) preserves the weight if one also negates the couplings in \(S\), and it reverses \(Y\). Thus \(F\) is odd under simultaneous negation of the cut variables. In particular its conditional mean vanishes. We give the two first-moment estimates explicitly. For the \(L^1\) Poincar\'e inequalities and related constants see~\cite{BELP,ILHV}.

For Gaussian couplings take independent standard Gaussian vectors \(x,y\) on the cut. Along \(x_t=x\cos t+y\sin t\) the vectors \(x_t,\dot x_t\) are independent standard Gaussians at each fixed \(t\). Writing \(\E_S\) for expectation with the exterior fixed, integrate from \(x\) to \(-x\) to obtain
\[
 2\E_S|F| \le \int_0^\pi \E_S|\nabla F(x_t)\cdot\dot x_t|\,dt
 =\pi\sqrt{2/\pi}\,\E_S\norm{\nabla F}.
\]
The finite Gibbs quotient satisfies \(\partial_{J_e}F=\beta u_e\), with \(|u_e|\le1\). This proves the Gaussian assertion.

On the sign cube let \(D_e h(x)=(h(x)-h(x^e))/2\), where \(x^e\) flips sign \(e\).
Write \(T_\rho h(x)=\E_\xi h(x\xi)\) with independent signs \(\xi_e\) of mean \(\rho\). For \(h=\operatorname{sgn}F\), zero at zero, Walsh expansion gives
\[
 \E_S|F|=\int_0^1 \E_S\sum_{e\in S}D_e F\,D_e T_\rho h\,\frac{d\rho}{\rho}.
\]
Indeed the constant term of \(F\) vanishes, and each Walsh set of size \(k\ge1\) receives multiplier \(\int_0^1 k\rho^{k-1}\,d\rho=1\).
For fixed \(x\) and \(0<\rho<1\), averaging first in \(\xi_e\) gives
\[
 D_e T_\rho h(x)=\frac{\rho}{1-\rho^2}\E_\xi[(\xi_e-\rho)h(x\xi)] .
\]
The standardized centered coordinates are orthonormal, so Bessel's inequality yields \(\norm{D T_\rho h(x)}\le\rho/\sqrt{1-\rho^2}\). Integration gives \(\E_S|F|\le(\pi/2)\E_S\norm{DF}\). Reweighting by \(\exp(-2\beta J_e X_e)\) when a sign flips gives exactly
\[
 |D_e F|=
 \frac{\sinh(2\beta)|u_e|}
 {2(\cosh(2\beta)-J_e\sinh(2\beta)\av{X_e})}
 \le \frac{e^{4\beta}-1}{4}|u_e|.
\]
Taking the remaining disorder expectation proves~\eqref{onecut}.
\end{proof}

\begin{lemma}\label{combine}
For a family of separating cuts \(S_k\) and deterministic \(w_k\ge0\) with \(\sum_k w_k=1\),
\begin{equation}\label{cross}
 (\E|F|)^2\le A_\beta^2\sum_{k,l} w_kw_l\,\E\norm{C_{S_k,S_l}}_{\rm op}.
\end{equation}
\end{lemma}

\begin{proof}
At fixed \(J\), take \(v_k=u_{S_k}/\norm{u_{S_k}}\) if the norm is positive and \(v_k=0\) otherwise. The coefficients in
\(W=\sum_k w_k v_k\cdot X_{S_k}\)
are deterministic under the Gibbs measure. Thus
\[
 \sum_k w_k\norm{u_{S_k}}=\Cov_J(Y,W)\le\sqrt{\Var_J W}.
\]
Average over \(J\) and use Lemma~\ref{cut} on the left. By Jensen the square of the right-hand average is at most
\[
 \E\Var_J W=\E\sum_{k,l} w_k w_l v_k^\top C_{S_k,S_l} v_l
 \le\sum_{k,l} w_k w_l\,\E\norm{C_{S_k,S_l}}_{\rm op}.
\]
\end{proof}

The directions in this proof may depend on all the couplings. In particular, averaging the matrix before taking its norm would lose control of the test directions.

\section{Spatial averaging and bond separation}\label{geometry}

Return to \(\Lambda\). Write \(S_k(a)\) for the edges between the sup-norm spheres of radii \(k-1\) and \(k\) about \(a\), keeping just the edges present in the box. These are separating cuts whenever \(1\le k\le\norm{a-b}_\infty\). Put \(r_j=2^j\) and \(I_j=[r_j,2r_j)\cap\Z\).
For a finite set of nonnegative indices and probability weights \(b_j\) on it, assign weight \(b_j/r_j\) to each shell in \(I_j\). Suppose \(r_j\le L^\gamma/8\) for every index used, where \(0<\gamma<1\).

Define the following nonnegative quantities at fixed \(J\).
\[
 T_{ij}=\frac{1}{V r_i r_j}\sum_{a\in\Lambda}
 \sum_{k\in I_i,\,l\in I_j}\norm{C_{S_k(a),S_l(a)}}_{\rm op}.
\]
For the fraction \(O(L^{-2(1-\gamma)})\) of ordered vertex pairs with \(\norm{a-b}_\infty\le L^\gamma\), use \(|F|\le1\). For every other pair all selected shells separate the sites, and the right side of~\eqref{cross} is independent of \(b\) at fixed \(a\). Jensen over pairs, followed by~\eqref{cross}, gives
\begin{equation}\label{avg}
 P_L^2\le C_0 L^{-2(1-\gamma)}
 + A_\beta^2\sum_{i,j} b_i b_j\,\E T_{ij}.
\end{equation}
Hereafter \(C_0\) denotes a finite absolute constant which may increase. Every edge separation in this sum is at most \(4\max(r_i,r_j)\).

\subsection{Two counts}

Assume \(i\le j\). For a distance cutoff \(h\ge1\), replace each block in \(T_{ij}\) by the matrix with entries retained only at \(d(e,f)<h\). Each shell consists of at most four straight sides of radial edges, possibly shortened by the box. A ball of radius \(h\) meets at most \(C_0 h\) edges of one shell. Every row and column of the retained matrix therefore has absolute sum at most \(C_0 h\), since \(|C_{ef}|\le1\). Its operator norm is at most \(C_0 h\). Also a nonzero entry requires \(|k-l|\le h+1\). There are at most \(C_0 h\) such \(l\) for fixed \(k\). The contribution to \(T_{ij}\) is bounded by
\begin{equation}\label{near}
 C_0 h^2/r_j .
\end{equation}

Next keep only distances in a subset \(D_p\) of \([2^p,2^{p+1})\), where \(p\ge0\). We also allow \(D_0\subset[0,2)\). Put \(H_p=H_L(D_p)\). Bound each restricted block by its Hilbert--Schmidt norm. Two independent counts control the average.
\begin{enumerate}
\item At most \(C_0 V r_i 2^p\) triples \((a,k,l)\) contribute. Indeed \(a\) and \(k\) have at most \(V r_i\) choices, and \(|k-l|\le 2^{p+1}+1\).
\item The sum of the squared Hilbert--Schmidt norms over these triples is at most \(C_0 r_i^2 V H_p\). Given an ordered edge pair \((e,f)\), the first edge confines the center \(a\) to distance at most \(2r_i+1\) from one of its endpoints. For each such center an edge belongs to at most one shell, fixing both \(k\) and \(l\) if the pair contributes.
\end{enumerate}
Cauchy--Schwarz over the triples, followed by division by \(V r_i r_j\), bounds the contribution of this distance range by
\begin{equation}\label{counts}
 C_0\frac{\sqrt{r_i 2^p}}{r_j}\sqrt{H_p}
 = C_0\,2^{-(j-i)/2}2^{-(j-p)/2}\sqrt{H_p},
 \qquad p\le j+2.
\end{equation}
Higher \(p\) cannot occur. The triangle inequality lets us add these contributions. The counts precede any expectation in \(J\).

\subsection{Proof of Theorem~\ref{main}}

Choose \(2\alpha<\eta<\gamma\) and take every dyadic index \(j\) with \(L^\eta\le r_j\le L^\gamma/8\). Their number \(n\) is comparable to \(\log L\), with constants depending on the exponents. Put \(b_j=1/n\).
By~\eqref{near}, distances below \(h=L^\alpha\) cost at most \(C_0 L^{2\alpha-\eta}\) in the weighted average. For all other distances use~\eqref{counts} with
\[
 D_p=[2^p,2^{p+1})\cap[L^\alpha,L^\gamma].
\]
Sum first over \(i\le j\) and then over \(j\ge p-2\) at each \(p\). Both geometric factors in~\eqref{counts} sum to bounded constants. Symmetry covers the other half. There are \(O(\log L)\) distance ranges, so the remaining contribution to the weighted average is at most
\[
 \frac{C_0}{n^2}\sum_p\sqrt{H_p}
 \le \frac{C_0\sqrt{1+\log L}}{n^2}
       \sqrt{H_L([L^\alpha,L^\gamma])}.
\]
Equation~\eqref{avg} now gives~\eqref{band} with
\(\delta=\min\{2-2\gamma,\eta-2\alpha\}>0\).
If \(P_L\ge q_0\), take \(L\) large enough that the first term in~\eqref{band} is at most \(q_0^2/2\). Squaring the resulting lower bound on \(\E\sqrt{H_L([L^\alpha,L^\gamma])}\) and applying Jensen gives the first lower bound in~\eqref{lower}. Equation~\eqref{identity} and \(|E|\le2V\) give the second.
\hfill\(\square\)

\subsection{Choosing the shell weights and proving Theorem~\ref{prefix}}

Write \(A_L(s)=\E\sqrt{H_L([0,s])}\). To see what can be inferred from estimates at only some distances, we keep the contribution of each shell scale separate. Put \(N=\lfloor\log_2(L^\gamma/8)\rfloor\), with \(0<\gamma<1\). Use \(D_0=[0,2)\) and \(D_p=[2^p,2^{p+1})\) for \(p\ge1\), so that \(H_p=H_L(D_p)\) includes the diagonal when \(p=0\). For \(1\le j\le N\) put
\[
 \lambda=2^{-1/2},\qquad
 h_j=1+\sum_{p=0}^{j+2}\lambda^{j-p}\E\sqrt{H_p},\qquad
 Z=\sum_{j=1}^N h_j^{-1},\qquad b_j=\frac{1}{Zh_j}.
\]
The weights are deterministic. For \(i\le j\), \eqref{counts} gives \(\E T_{ij}\le C_0\lambda^{j-i}h_j\).
The choice of \(b_j\) cancels the factor \(h_j\) in the upper triangle. By symmetry,
\[
 \sum_{i,j} b_i b_j\,\E T_{ij}
 \le \frac{2C_0}{Z}\sum_{i=1}^N b_i\sum_{j=i}^N \lambda^{j-i}
 \le \frac{2C_0}{(1-\lambda)Z}.
\]

Take the disjoint blocks \(m\le j<2m\) for \(m=1,2,4,\ldots\) with \(2m-1\le N\). In such a block all bins used end by \(s_m=2^{2m+2}\). Summing first over \(j\) at each \(p\), then applying Cauchy--Schwarz before taking expectation, gives
\[
 \sum_{j=m}^{2m-1} h_j
 \le m+C_0\sum_{p=0}^{2m+1}\E\sqrt{H_p}
 \le m+C_0\sqrt m\, A_L(s_m).
\]
The sum of reciprocals on this block is at least \(m^2/\sum_{j=m}^{2m-1}h_j\). By~\eqref{avg} this proves, for some \(K\) independent of \(L\),
\begin{equation}\label{sums}
 P_L^2 \le K L^{-2(1-\gamma)} + \frac{K}{B_L},\qquad
 B_L=\sum_{\substack{m=1,2,4,\ldots\\ 2m-1\le N}}
 \frac{m^{3/2}}{\sqrt m+A_L(s_m)}.
\end{equation}
Since \(s_m\le 2^{N+3}\le L^\gamma\), hypothesis~\eqref{cumul} makes each summand at least a positive constant depending only on \(A\). There are order \(\log\log L\) complete blocks. This proves Theorem~\ref{prefix}.
\hfill\(\square\)

\section{A test for individual pairs}

The preceding theorems average over the locations of the two spins. If estimates on individual bond pairs are available, Lemma~\ref{combine} also gives a uniform two-point test. Here we can take any finite free rectangle in \(\Z^2\).

\begin{corollary}\label{point}
Suppose that for every pair of edges of every such rectangle, with \(d=d(e,f)\),
\begin{equation}\label{point-hyp}
 \E C_{ef}^2\le D\,\frac{[\log(2+d)]^{2p}}{(1+d)^2},\qquad p\in\{0,1\},
\end{equation}
for a uniform finite \(D\). As \(r=\norm{a-b}_\infty\to\infty\),
\[
 \E|\av{\sigma_a\sigma_b}|=
 \begin{cases}
 O_{\beta,D}((\log r)^{-1/2}) & p=0,\\
 O_{\beta,D}((\log\log r)^{-1/2}) & p=1.
 \end{cases}
\]
\end{corollary}

\begin{proof}
Take \(0\le j\le n\) with \(n\) maximal such that \(2r_n\le r\), and abbreviate \(S_k=S_k(a)\). For \(i\le j,\ k\in I_i,\ l\in I_j\) the distances are at most \(4r_j\). For a fixed \(e\in S_k\), every edge \(f\in S_l\) satisfies \(d(e,f)\ge |k-l|-1\), and at most \(C_0 s\) such edges have \(1+d(e,f)\le s\) for \(s\ge1\), by the straight sides of the shell. Summing in dyadic ranges of \(1+d\) starting at \(\max(1,|k-l|)\) gives
\[
 \sum_{f\in S_l}(1+d(e,f))^{-2}\le C_0/(1+|k-l|).
\]
Since \(|S_k|\le C_0 r_i\), the root mean square Hilbert--Schmidt bound yields
\[
 \E\norm{C_{S_k,S_l}}_{\rm op}
 \le C_0\sqrt D\,(1+j)^p\sqrt{\frac{r_i}{1+|k-l|}}.
\]
Averaging the inverse square root over \(l\in I_j\) costs at most \(C_0/\sqrt{r_j}\), uniformly in \(k\). The average over \(k,l\) is thus bounded by
\(C_0\sqrt D\,(1+j)^p\,2^{-(j-i)/2}\).

Put \(g_j=(1+j)^p\), \(B_n=\sum_{j=0}^n 1/g_j\). Give each shell in \(I_j\) weight \(1/(B_n r_j g_j)\). Summing~\eqref{cross} over \(i\le j\) and using symmetry gives
\[
 (\E|\av{\sigma_a\sigma_b}|)^2
 \le \frac{2C_0 A_\beta^2\sqrt D}{B_n^2}
    \sum_{i=0}^n\frac1{g_i}\sum_{j=i}^n 2^{-(j-i)/2}
 \le \frac{C_1 A_\beta^2\sqrt D}{B_n}.
\]
The two choices of \(p\) give the stated rates.
\end{proof}

\section{Sparse distance cutoffs and perturbations of the bonds}

We can dispense with the uniformity in~\eqref{cumul} if we only seek convergence. We can also use a measurement involving two slightly different samples of the couplings. Let \(J^t\) have correlation \(e^{-t}\) with \(J\) in each coordinate, independently across edges. For normal couplings take \(J^t=e^{-t}J+\sqrt{1-e^{-2t}}J'\) with an independent copy \(J'\). For signs retain each coupling with probability \(e^{-t}\) and otherwise replace it with an independent fair sign. Write
\begin{equation}\label{loss}
 D_L(t)=\frac{1}{2V}\sum_{e\in E}\E\big(m_e(J)-m_e(J^t)\big)^2
 =\frac1V\sum_{e\in E}\E\big[m_e(J)^2-m_e(J)m_e(J^t)\big].
\end{equation}
The second equality uses stationarity. Thus \(D_L(t)\) measures the drop in expected link overlap, normalized per site. For Gaussian disorder, Chatterjee~\cite[Theorems 1.6 and 1.7]{Ch09} gives a positive lower bound on the expected perturbed bond overlap and a bound on its thermal fluctuations at positive noise. Here we ask how fast the mean changes near zero noise.

\begin{theorem}\label{sparse}
We have \(P_L\to0\) if at least one of the following two bounds holds.
\begin{align}
 \liminf_{s\to\infty}\frac{\limsup_{L\to\infty} A_L(s)}{(\log s)^{3/2}}&<\infty,\label{dist}\\
 \liminf_{t\downarrow0}\frac{\limsup_{L\to\infty} D_L(t)}{t(\log(1/t))^3}&<\infty.\label{noisetest}
\end{align}
In particular, along any sequence of box sizes with \(\E\av{R^2}\ge q_0>0\), both ratios tend to infinity when the inner \(\limsup\) is taken along that sequence.
\end{theorem}

\begin{proof}
First suppose~\eqref{dist} holds. For arbitrarily large fixed \(s\) we have \(\limsup_L A_L(s)\le C(\log s)^{3/2}\) with the same \(C\). Choose the largest power of two \(m\) with \(s_m\le s\). Since \(s<s_{2m}\), \(\log s=O(m)\). Monotonicity of \(A_L\) shows that the corresponding summand in~\eqref{sums} is bounded below by a common positive constant for all sufficiently large \(L\). Choose any finite number of distinct such \(m\)'s before taking \(L\) large enough to include all their blocks and satisfy all their bounds. Hence \(B_L\to\infty\), proving the first implication.

For the second implication, we show that for \(s\ge1\),
\begin{equation}\label{compare}
 A_L(s)^2\le \E H_L([0,s])\le K_\beta s^2D_L(s^{-2}).
\end{equation}
Fix \(e\). Use \(B=\{f:d(e,f)\le s\}\) and \(b=|B|\le 8(2\lfloor s\rfloor+1)^2\le72s^2\), since every such edge has an endpoint near one of the endpoints of \(e\). Expand \(g=m_e(J)\) in the product orthonormal Walsh or Hermite basis in all the couplings. Write \(a_\nu\) for its coefficients and \(n=n(\nu)=\sum_{f\in B}\nu_f\) for the degree on \(B\) alone. For \(M_i=\sum_\nu n^i a_\nu^2\), we claim
\begin{equation}\label{degree}
 M_1\ge c_\beta \sum_{f\in B}\E C_{ef}^2,\qquad
 M_2\le K_\beta b M_1.
\end{equation}

For signs each \(\nu_f\) is zero or one. Thus \(n\le b\) and \(M_1=\sum_{f\in B}\E|D_f g|^2\) with the half-difference of Lemma~\ref{cut}. The sign reweighting identity in its proof applies with \(Y=X_e\), including \(f=e\). Bounding the denominator above by \(2e^{2\beta}\) gives \(|D_f g|\ge(1-e^{-4\beta})|C_{ef}|/4\).

For normal couplings the Gibbs quotient and \(X_f^2=1\) give
\[
 \partial_f g=\beta C_{ef},\qquad
 \partial_f^2 g=-2\beta m_f\partial_f g .
\]
In the normalized Hermite basis, Gaussian integration by parts gives the coefficient of \(\partial_f g\) at \(\nu\) as \(\sqrt{\nu_f+1}\,a_{\nu+\mathbf 1_f}\), where \(\mathbf 1_f\) is the coordinate vector. The function and its first two derivatives are bounded, so this applies twice. Parseval then gives
\begin{align*}
 M_1&=\sum_{f\in B}\E|\partial_f g|^2,\\
 M_2&\le b\sum_{f\in B}\sum_\nu\nu_f^2 a_\nu^2
 = b\sum_{f\in B}\E\big[|\partial_f g|^2+|\partial_f^2 g|^2\big]
 \le b(1+4\beta^2)M_1 .
\end{align*}
Here the first inequality is Cauchy--Schwarz on the block coordinates. This proves~\eqref{degree}.

The noise multiplier on the basis element indexed by \(\nu\) is \(e^{-t|\nu|}\), where \(|\nu|\) is the total degree. This follows by independence for signs and by conditioning the Hermite generating function \(\exp(uJ_f^t-u^2/2)\) on \(J_f\) for normals. As \(|\nu|\ge n\),
\begin{align*}
 \tfrac12\E(g(J)-g(J^t))^2
 &=\sum_\nu(1-e^{-t|\nu|})a_\nu^2\\
 &\ge t\sum_\nu \frac{n a_\nu^2}{1+tn}
 \ge \frac{tM_1^2}{M_1+t M_2}.
\end{align*}
The last step is Cauchy--Schwarz, with the lower bound understood as zero when \(M_1=0\). The use of block degree in~\eqref{degree} ensures that \(tb\le72\) for \(t=s^{-2}\), independently of the volume. Applying~\eqref{degree}, summing over \(e\) and dividing by \(V\) gives the second inequality in~\eqref{compare}. The first is Jensen's inequality.

Now set \(s=t^{-1/2}\) in~\eqref{compare} before taking the inner limit superior. Condition~\eqref{noisetest} implies~\eqref{dist}. Both arguments apply along every subsequence, which proves the last assertion since \(\E\av{R^2}\le P_L\).
\end{proof}

The order of limits allows the cutoff or the noise level to be held fixed while the box grows. A rate as \(t\downarrow0\) is still needed for~\eqref{noisetest}. The validity of either condition at low temperature remains open.

\end{document}